\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Weighted sums of strongly Rayleigh variables are within O(1) of sums of independent coin flips},pdfauthor={August Norman}}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Var}{Var}\newcommand{\E}{\mathbb E}\renewcommand{\P}{\mathbb P}\newcommand{\eps}{\varepsilon}
\title{Weighted sums of strongly Rayleigh variables are within $O(1)$ of sums of independent coin flips}
\author{August Norman}\date{29 December 2026; revised 2 January 2027}
\begin{document}\maketitle\emergencystretch=3em
\begin{abstract}
Let $X=(X_1,\dots,X_d)$ be a random vector in $\mathbb Z_{\ge0}^d$ with real stable probability generating polynomial, and let $a\in[0,1]^d$. We construct a sum $Y$ of independent Bernoulli variables and a coupling with $|Y-\sum a_iX_i|\le C$, where $C$ is an absolute constant. For $d=1$, $a=2/3$ this answers Question 3 of Ghosh, Liggett and Pemantle (2016) positively, and the first part of Open Problem 4.6 in the arXiv version of Tang and Tang's survey. Question 4 of Ghosh, Liggett and Pemantle asks for an $o(M^{1/3})$ approximation for every positive weight vector. We show that the answer is yes, with error $O(1)$, if all weights are at most $1$, and no for every weight vector with an entry above $1$. The proof and the text were generated by an AI model. The answer to Question 3, for every ratio in $[0,1]$, has been checked in the Lean proof assistant. The answer to Question 4 has not.
\end{abstract}

\section{Results}
\emph{Poisson binomial} (PB) means: a finite sum of independent $\{0,1\}$-valued variables, constants allowed. A polynomial $f\in\mathbb R[z_1,\dots,z_d]$ is \emph{real stable} if it has no zero with all $\operatorname{Im}z_i>0$.

Ghosh, Liggett and Pemantle \cite{GLP} call a construction of a variable $Z$ with stable generating polynomial and $|Z-aX|=O(1)$ a \emph{stable multiplication by $a$}. They gave one for $a=1/k$, and asked:
\begin{quote}
\textbf{Question 3 of \cite{GLP}.} Is there an $O(1)$ stable multiplication by $2/3$?

\textbf{Question 4 of \cite{GLP}.} Let $X$ have real stable probability generating polynomial with maximum value $M$ and let $a$ be a positive real vector. Find a stable $o(M^{1/3})$ approximation to $a\cdot X$.
\end{quote}
Liggett's last paper \cite{Liggett} studies $\lfloor jX/k\rfloor$ and leaves Question 3 open. Tang and Tang \cite{TT} ask in Open Problem 4.6 whether $\mathrm{Bin}(3n,\frac12)$ multiplied by $2/3$ is within $o(n)$ of a PB variable. As printed, that problem has $Y\sim\mathrm{PB}(p_1,\dots,p_n)$, with $n$ coins, while their definition (4.6) of $\mathrm{Acc}(2X/3)$ allows $Y$ to take values in $\{0,\dots,2n\}$, that is, $2n$ coins. With only $n$ coins the answer is trivially no: $2X/3$ takes the value $2n$ and $Y\le n$, so $W_\infty\ge n$. We take the version with $2n$ coins to be the intended one, and that is the one answered here.

\begin{theorem}\label{main}
There is an absolute constant $C$ such that the following holds. Let $X\in\mathbb Z_{\ge 0}^d$ be bounded, with real stable generating polynomial $f(z)=\E z^X$, and let $a\in\mathbb R^d$ satisfy $\max(0,a_1,\dots,a_d)-\min(0,a_1,\dots,a_d)\le1$. Then there are an integer $k$, a PB variable $Y$, and a coupling with $|k+Y-\sum_i a_iX_i|\le C$ almost surely. If all $a_i\ge0$ one can take $k=0$.
\end{theorem}

\begin{corollary}\label{cor}
\begin{enumerate}
\item For every PB variable $X$ and every $a\in[0,1]$ there is a PB variable $Y$ with $W_\infty(aX,Y)\le C$. In particular there is an $O(1)$ stable multiplication by $2/3$, and for $X\sim\mathrm{Bin}(3n,1/2)$ the quantity $\mathrm{Acc}(2X/3)$ of Tang and Tang satisfies $\frac13\le\mathrm{Acc}(2X/3)\le C$. (Here $Y$ takes values in $\{0,\dots,2n\}$, as the definition of $\mathrm{Acc}$ requires.)
\item If $K$ is a Hermitian matrix with $0\preceq K\preceq I$ and $\mathcal S$ is the determinantal process with kernel $K$, then for all weights $a_i\in[0,1]$ the statistic $\sum_{i\in \mathcal S}a_i$ is within $C$ of a sum of independent coin flips.
\item If $X^{(n)}$ have real stable generating polynomials, $a^{(n)}\in[0,1]^{d_n}$ and $\Var(a^{(n)}\!\cdot X^{(n)})\to\infty$, then $a^{(n)}\!\cdot X^{(n)}$ is asymptotically normal.
\end{enumerate}
\end{corollary}
\begin{proof}
(1) and (2) are special cases ($2X/3$ has the atom $2/3$, at distance $1/3$ from $\mathbb Z$; in the construction below $L=M=2n$ and no sure coins are added). We do not determine $\mathrm{Acc}(2X/3)$ exactly, which is the second part of Open Problem 4.6. (3) follows from the theorem and the CLT for PB variables, since the standard deviations of $k+Y$ and $a\cdot X$ differ by at most $C$.
\end{proof}
Item (3) is not new. It is the hypothesis asked for in Question 1 of Ghosh--Liggett--Pemantle and was established by Michelen and Sahasrabudhe \cite{MS}.

\begin{remark}[The weights must be at most 1]\label{neces}
Let $a>1$, $X\sim\mathrm{Bin}(n,1/2)$, and suppose $Y$ is PB with $|Y-aX|\le\delta_n$, $\delta_n=o(\sqrt n)$. The support of $Y$ has length at most $an+2\delta_n$, so $\Var Y\le (an+2\delta_n)/4$. But $\sqrt{\Var Y}\ge a\sqrt n/2-\delta_n$, so $a^2\le a$, a contradiction. For a positive weight vector with some $a_i>1$, take $X_i\sim\mathrm{Bin}(n,1/2)$ and all other coordinates $0$. So Question 4 has a negative answer for every such vector, and Theorem \ref{main} gives a positive answer for all others.
\end{remark}

\begin{remark}[Relation to earlier work]
The positivity in Lemma \ref{mono} and the resulting integral representation also follow from Theorem 1.3 of Zhang's preprint \cite{Zhang} of November 2026, which proves angular monotonicity by a different argument and uses it for concentration inequalities. The proof below is independent of it. That paper does not discuss approximation by PB variables or couplings.
\end{remark}

\section{The construction}
\begin{lemma}\label{mono}
Let $g(z_1,\dots,z_d)\not\equiv0$ be a homogeneous real stable polynomial with nonnegative coefficients, $r_i>0$, and let $\theta_1,\dots,\theta_d$ be real with $\max\theta_i-\min\theta_i<\pi$. Then at $z_i=r_ie^{i\theta_i}$ we have $g(z)\ne0$ and
\[\sum_i\theta_i\,\partial_{\theta_i}\log|g(z)|\le0.\]
\end{lemma}
\begin{proof}
By homogeneity and stability, $g\neq0$ whenever the $z_i$ lie in a common open half-plane bounded by a line through $0$; this gives $g(z)\ne0$. Order the variables so that $\theta_1\ge\dots\ge\theta_d$, and put $D_k=\sum_{i\le k}\partial_{\theta_i}\log|g|$. Then
$\sum\theta_i\partial_{\theta_i}\log|g|=\sum_{k<d}(\theta_k-\theta_{k+1})D_k+\theta_dD_d$, and $D_d=0$ by homogeneity. We show $D_k\le0$ for $k<d$. Let $p(\lambda)=g(\lambda z_1,\dots,\lambda z_k,z_{k+1},\dots,z_d)$, so $p(1)\ne0$ and $D_k=\frac{d}{d\alpha}\log|p(e^{i\alpha})|$ at $\alpha=0$.

\emph{$p$ has no zero in the open lower half-plane.} Let $\lambda=\rho e^{i\alpha}$ with $-\pi<\alpha<0$. The arguments of the variables are $\alpha+\theta_i$ $(i\le k)$ and $\theta_j$ $(j>k)$. Within each group they differ by less than $\pi$. Across groups, $\theta_j-(\alpha+\theta_i)\le-\alpha<\pi$ because $\theta_j\le\theta_i$, and $(\alpha+\theta_i)-\theta_j<\alpha+\pi<\pi$. So all variables lie in a common open half-plane and $p(\lambda)\neq0$.

So every zero of $p$ is $0$ or $|\lambda|e^{i\varphi}$ with $\varphi\in[0,\pi]$. A zero $|\lambda|e^{i\varphi}\neq0$ contributes $\frac{d}{d\alpha}\big|_{0}\tfrac12\log(1+|\lambda|^2-2|\lambda|\cos(\alpha-\varphi))=-|\lambda|\sin\varphi/|1-\lambda|^2\le0$, and a zero at $0$ contributes $0$.
\end{proof}

\textbf{Setup.} Let $X,f,a$ be as in Theorem \ref{main}, and $n=\deg f$. Put $X_0=n-\sum X_i$, $a_0=0$. The homogenisation $g(z_0,\dots,z_d)=\E\prod_{i\ge0} z_i^{X_i}$ is real stable because $f$ is real stable with nonnegative coefficients \cite[Theorem 4.5]{BBL}. Let $b_i=a_i-\min_{j\ge0}a_j\in[0,1]$. Then $a\cdot X=\sum_{i\ge 0}b_iX_i+n\min_ja_j$. Assume first that $\max b_i<1$. Let $m=\min\sum b_iX_i$ over the support, and
\[A=\textstyle\sum_{i\ge0}b_iX_i-m\ge0,\qquad G(z)=\E z^A,\qquad L=\max A .\]
So $a\cdot X=A+\kappa$ with $\kappa$ constant, and $\kappa=m\ge0$ if all $a_i\ge0$. If $L=0$ the theorem is trivial, so let $L>0$. $G$ is defined on $\mathbb C\setminus(-\infty,0]$ with principal powers, and extends continuously to the upper edge $z=te^{i\pi}$, $t>0$. By Lemma \ref{mono} with angles $\theta b_i$, $0\le\theta\le\pi$, it has no zeros on $\{re^{i\theta}:r>0,\ 0\le\theta\le\pi\}$. As $z\to0$, $G(z)\to\P(A=0)>0$, and $G(z)\sim\P(A=L)z^L$ at infinity. Define
\[F(t)=\tfrac1\pi\arg G(te^{i\pi})\qquad(t>0),\]
with the branch of $\arg$ that is $0$ on the positive axis. Then $F(0+)=0$ and $F(\infty)=L$. $F$ is nondecreasing: with $z_i=t^{b_i}e^{i\pi b_i}$ and $\theta_i=\pi b_i$,
\[\pi\,t F'(t)=\operatorname{Im}\sum_i b_i z_i\partial_i\log g(z)=-\tfrac1\pi\sum_i\theta_i\partial_{\theta_i}\log|g(z)|\ge0 .\]
(The factor $z^{-m}$ changes $\arg$ by a constant, and $\partial_{\theta_i}\log|g|=-\operatorname{Im}(z_i\partial_i\log g)$.)

\begin{lemma}\label{rep} For $z\in\mathbb C\setminus(-\infty,0]$, $\displaystyle\log G(z)=\int_0^\infty\log\frac{z+t}{1+t}\,dF(t).$
\end{lemma}
\begin{proof}
$q=G'/G$ is analytic on the slit plane, continuous up to both edges, $O(|z|^{\delta-1})$ at $0$ for some $\delta>0$, and $L/z+O(|z|^{-1-\delta})$ at $\infty$. Cauchy's formula on the slit plane gives $q(z)=\int_0^\infty\rho(t)\,dt/(z+t)$ with $\rho(t)=-\frac1\pi\operatorname{Im}q(te^{i\pi})$. Since $\frac{d}{dt}\log G(te^{i\pi})=-q(te^{i\pi})$, $\rho=F'$. Integrate from $1$ to $z$, using $G(1)=1$.
\end{proof}

\textbf{Definition of $Y$.} Let $t_i=\min\{t:F(t)=i-\frac12\}$ for $i=1,\dots,M$, where $M=\#\{i\ge1:i-\frac12<L\}$. Let $Y$ be the sum of $M$ independent Bernoulli variables with success probabilities $1/(1+t_i)$. Then
\[\log\E z^Y=\int_0^\infty\log\frac{z+t}{1+t}\,dN(t),\quad N(t)=\#\{i:t_i\le t\},\qquad |N(t)-F(t)|\le\tfrac12,\quad |M-L|\le\tfrac12 .\]
(For $X\sim\mathrm{Bin}(m,\frac12)$ and $d=1$: $t_i=\big(\sin(\pi F_i)/\sin(\pi(a-F_i))\big)^{1/a}$, $F_i=(i-\frac12)/m$.)

Let $w(\zeta)=\log\E e^{\zeta Y}-\log\E e^{\zeta A}$ for $|\operatorname{Im}\zeta|<\pi$.
\begin{lemma}\label{w}
For real $u$: $|w(u)|\le\frac{|u|}2$ and $|w''(u)|\le\frac14$. For $|\operatorname{Im}\zeta|<\pi$, with $\theta=\operatorname{Im}\zeta$: $|w'(\zeta)|\le\frac12\,\frac{\theta}{\sin\theta}$; in particular $|w'|\le\frac\pi4$ for $|\theta|\le\frac\pi2$.
\end{lemma}
\begin{proof}
Integrate by parts. The boundary terms vanish, since $N-F=0$ near $t=0$ in the limit, and $\log\frac{z+t}{1+t}\to0$ as $t\to\infty$. With $z=e^\zeta$,
\[w=-\!\int_0^\infty\!(N-F)\Big[\frac1{z+t}-\frac1{1+t}\Big]dt,\quad w'=\int_0^\infty\!(N-F)\frac{z\,dt}{(z+t)^2},\quad w''=\int_0^\infty\!(N-F)\frac{z(t-z)}{(z+t)^3}dt .\]
For $z>0$ the first bracket has constant sign and integral $-\log z$. Next, $\int_0^\infty\frac{|z|dt}{|z+t|^2}=\int_0^\infty\frac{ds}{s^2+2s\cos\theta+1}=\frac\theta{\sin\theta}$. Finally $\int_0^\infty\frac{|s-1|}{(1+s)^3}ds=\frac12$, as $\frac{d}{ds}\frac{s}{(1+s)^2}=\frac{1-s}{(1+s)^3}$.
\end{proof}

\section{From generating functions to a coupling}
From here on only the following properties of the pair $(A,Y)$ are used, with $Y$ PB:
\begin{itemize}
\item[(H)] $\min A=\min Y=0$, $|\max A-\max Y|\le\frac12$; $|w(u)|\le|u|$ and $|w''(u)|\le\frac14$ for real $u$; $|w'(\zeta)|\le\frac32$ for $|\operatorname{Im}\zeta|\le\frac\pi2$.
\end{itemize}
(H) also holds for the reflected pair $(L-A,\,M-Y)$, whose $w$ is $w(-\zeta)+(M-L)\zeta$; this is why the constants in (H) are weaker than those in Lemma \ref{w} ($\frac\pi4+\frac12<\frac32$). If $M=0$ then $Y=0$ and $0\le A\le\frac12$, so assume $M\ge1$.

\begin{proposition}\label{tail}
There is an absolute $C_0$ such that under (H), for all $x\ge\E A$ and both orders $(P,Q)=(Y,A)$, $(A,Y)$: $\P(P\ge x+C_0)\le\P(Q\ge x)$.
\end{proposition}

\begin{proof}[Proof of Theorem \ref{main} from Proposition \ref{tail}]
Apply the proposition to the reflected pair $(L-A,M-Y)$. Since $|M-L|\le\frac12$, after increasing $C_0$ by $\frac12$ we get $\P(P\le y-C_0)\le\P(Q\le y)$ for all $y\le\E A$ and both orders. We claim $\P(P\ge x+2C_0)\le\P(Q\ge x)$ for all real $x$. For $x\ge\E A$ this is the proposition. For $\E A-C_0\le x<\E A$, $\P(P\ge x+2C_0)\le\P(P\ge\E A+C_0)\le\P(Q\ge\E A)\le\P(Q\ge x)$. For $x<\E A-C_0$ use the reflected statement with $P,Q$ exchanged and $y=x+C_0$: $\P(Q<x)\le\P(Q\le x)\le\P(P\le x+C_0)\le\P(P<x+2C_0)$. The claim for both orders says that the quantile functions of $A$ and $Y$ differ by at most $2C_0$, so the quantile coupling has $|A-Y|\le2C_0$. Then $a\cdot X=A+\kappa$ is within $2C_0+1$ of $Y+\lfloor\kappa\rfloor$; if $a\ge0$ then $\lfloor\kappa\rfloor\geq0$ is absorbed as sure coins.

If $\max b_i=1$, apply this to $(1-\frac1j)a$ and let $j\to\infty$. The variables $k_j+Y_j$ are integer valued and uniformly bounded, with a bounded number of non-constant coins, so along a subsequence the couplings converge in law, the limit has the same form, and the bound persists.
\end{proof}

\subsection{Regularity under tilting}
For real $u$ and $D\in\{A,Y\}$ let $\P_u$ be the law with density proportional to $e^{uD}$, let $G_D(u)=\E e^{uD}$, and let $\mu_D(u),V_D(u)$ be the mean and variance. (Only the marginal laws of $A$ and $Y$ are used.) By (H), at every $u$,
\begin{equation}\label{mv}|\mu_A-\mu_Y|\le\tfrac32,\qquad|V_A-V_Y|\le\tfrac14.\end{equation}
Under $\P_u$, $Y$ is again PB. Also $V_Y(u+s)\le e^{|s|}V_Y(u)$, because multiplying the odds of a coin by $e^s$ multiplies $p(1-p)$ by $e^s/(1-p+pe^s)^2\le e^{|s|}$. Write $\sigma^2=V_Y(u)$. $C_1,C_2,h_0,\sigma_0$ denote absolute constants.

\begin{lemma}\label{llt} Let $S$ be PB with variance $s^2\ge\sigma_0^2$. Then $\P(S=k)\le1/s$ for all $k$, and $\P(S=k)\ge\frac1{20s}$ if $|k-\E S|\le2s$.
\end{lemma}
\begin{proof}
Let $\varphi_j$ be the characteristic function of the $j$th centred coin, with variance $v_j\le\frac14$. For $|\theta|\le\pi$, $|\varphi_j(\theta)-1+\frac{v_j\theta^2}2|\le\frac{v_j|\theta|^3}6$ and $|e^{-v_j\theta^2/2}-1+\frac{v_j\theta^2}{2}|\le\frac{v_j^2\theta^4}8\le\frac{\pi}{32}v_j|\theta|^3$, so the two functions differ by at most $\frac13v_j|\theta|^3$. Both are at most $e^{-2v_j\theta^2/\pi^2}$ in modulus, since $|\varphi_j|^2=1-4v_j\sin^2(\theta/2)$. Telescoping, $|\prod\varphi_j-e^{-s^2\theta^2/2}|\le s^2|\theta|^3e^{-2s^2\theta^2/\pi^2}$. Fourier inversion gives $|\P(S=k)-\frac1{\sqrt{2\pi}s}e^{-(k-\E S)^2/2s^2}|\le\frac{5}{s^2}$, where the part of the Gaussian integral over $|\theta|>\pi$ is included. As $\frac1{\sqrt{2\pi}}<0.4$ and $\frac{e^{-2}}{\sqrt{2\pi}}>0.053$, $\sigma_0=2000$ works.
\end{proof}

\begin{lemma}\label{reg} If $\sigma\ge\sigma_0$ then, under the tilt $u$:
\begin{itemize}
\item[(R1)] $\sup_x|\P_u(A\le x)-\P_u(Y\le x)|\le C_1/\sigma$. Hence probabilities of any interval differ by at most $2C_1/\sigma$.
\item[(R2)] $\P_u(D\in I)\le C_2/\sigma$ for $D\in\{A,Y\}$ and every interval $I$ of length $1$.
\item[(R3)] $\P_u(D\in I)\ge\frac{h}{80\sigma}$ for $D\in\{A,Y\}$ and every closed interval $I\subset[\mu_Y(u)-2\sigma,\mu_Y(u)+2\sigma]$ of length $h\ge h_0$.
\end{itemize}\end{lemma}
\begin{proof}
(R1) Let $\varphi_A,\varphi_Y$ be the characteristic functions under $\P_u$. Then $\varphi_A(\theta)=\varphi_Y(\theta)e^{-(w(u+i\theta)-w(u))}$, so by (H), for $|\theta|\le\frac\pi2$, $|\varphi_A-\varphi_Y|\le C|\theta||\varphi_Y|\le C|\theta|e^{-2\sigma^2\theta^2/\pi^2}$. Let $U$ be independent with density proportional to $(\sin(\pi x/8)/x)^4$. Its characteristic function vanishes for $|\theta|\ge\frac\pi2$ and it has finite variance. By inversion,
\[I:=\sup_x|\P_u(A+U\le x)-\P_u(Y+U\le x)|\le\frac1{2\pi}\int_{-\pi/2}^{\pi/2}\frac{|\varphi_A-\varphi_Y|}{|\theta|}d\theta\le\frac{C}{\sigma}.\]
To remove $U$, fix $h$ with $\P(|U|\le h)\ge\frac34$ and let $q=\sup_x\P_u(Y\in(x,x+2h])\le(2h+1)/\sigma$ (Lemma \ref{llt}). Let $\Delta$ be the supremum in (R1), and let $H(x)=\P_u(A\le x)-\P_u(Y\le x)$. Given $\eps>0$ suppose $H(x_0)\ge\Delta-\eps$. Then $H\ge\Delta-\eps-q$ on $[x_0,x_0+2h]$, and $H\ge-\Delta$ everywhere, so either $\Delta\le q+\eps$ or $I\ge\E H(x_0+h-U)\ge\frac34(\Delta-\eps-q)-\frac14\Delta$. Either way $\Delta\le2I+2q+2\eps$. If instead $H(x_0)\le-\Delta+\eps$, use $[x_0-2h,x_0]$.

(R2) $Y$ has at most two atoms in $I$, each at most $1/\sigma$; for $A$ add $2C_1/\sigma$. (R3) $I$ contains at least $h/2$ integers, so by Lemma \ref{llt} the probability is at least $\frac h{40\sigma}$ for $Y$, and at least $\frac{h}{40\sigma}-\frac{2C_1}\sigma\ge\frac h{80\sigma}$ for $A$ once $h\ge h_0:=\max(2,160C_1)$.
\end{proof}

\subsection{Proof of Proposition \ref{tail}}
Fix absolute constants in this order: $K\ge\max(\sigma_0,\,h_0+2,\,80e(C_2+2C_1))$, and then $C_0>3K+\frac12$ large in terms of $K$. Let $x\ge\E A$. If $x+3K\ge\max Q$, then $x+C_0>\max Q+\frac12\ge\max P$ and the left side is $0$. Otherwise let $u$ solve $\mu_Q(u)=b:=x+3K$. This is possible as $\mu_Q$ increases from $0$ to $\max Q$, and $u>0$ since $\mu_Q(0)\le\E A+\frac32<b$. Put $\sigma^2=V_Y(u)$. By (H), $G_P(u)\le e^uG_Q(u)$. We use $\P(D\in B)=G_D(u)\E_u[e^{-uD};D\in B]$.

\medskip\noindent\textbf{Case I: $\sigma\le K$.} By \eqref{mv}, $V_Q(u)\le2K^2$, so Chebyshev gives $\P_u(|Q-b|\le3K)\ge\frac34$ and
$\P(Q\ge x)\ge\frac34G_Q(u)e^{-u(b+3K)}$.
For $0\le s\le1$, $V_P(u+s)\le eK^2+\frac12\le3K^2$, so $\log G_P(u+1)\le\log G_P(u)+\mu_P(u)+\frac32K^2\le\log G_Q(u)+u+b+\frac32+\frac32K^2$. By Markov's inequality $\P(P\ge x+C_0)\le G_P(u+1)e^{-(u+1)(b-3K+C_0)}$. Hence
\[\log\frac{\P(P\ge x+C_0)}{\P(Q\ge x)}\le u\,(1+6K-C_0)+\big(\tfrac32+\tfrac32K^2+3K+\log\tfrac43-C_0\big)\le0 .\]

\noindent\textbf{Case II: $\sigma>K$, $u\ge1$.} The interval $[b,b+h_0]$ is within $\frac32+h_0\le2\sigma$ of $\mu_Y(u)$, so (R3) gives $\P(Q\ge x)\ge G_Q(u)e^{-u(b+h_0)}\frac{h_0}{80\sigma}$. Splitting $[x+C_0,\infty)$ into unit intervals, (R2) gives
\[\P(P\ge x+C_0)\le G_P(u)e^{-u(x+C_0)}\frac{C_2}{\sigma(1-e^{-u})}\le G_Q(u)\,e^{u-u(b-3K+C_0)}\,\frac{2C_2}\sigma .\]
The ratio is at most $\frac{160C_2}{h_0}e^{u(1+3K+h_0-C_0)}\le1$, as $u\ge1$ and $C_0$ is large.

\medskip\noindent\textbf{Case III: $\sigma>K$, $0<u\le1$.} Let $y=x+C_0$ and $J_D=\E_u[e^{-u(D-y)};D\ge y]=\int_0^\infty ue^{-us}\P_u(y\le D\le y+s)\,ds$. By (R1), $J_P\le J_Q+2C_1/\sigma$. By (R2), $J_Q\le\frac{C_2}{\sigma(1-e^{-u})}$. Therefore
\begin{align*}\P(P\ge y)&=G_P(u)e^{-uy}J_P\le e^uG_Q(u)e^{-uy}\Big(J_Q+\frac{2C_1}\sigma\Big)\\&=\P(Q\ge y)+G_Q(u)e^{-uy}\Big((e^u-1)J_Q+\frac{2C_1e^u}\sigma\Big).\end{align*}
Since $(e^u-1)/(1-e^{-u})=e^u\le e$, the last bracket is at most $e(C_2+2C_1)/\sigma$. On the other hand $[x+2K,x+3K]\subset[x,y)$ is within $K+\frac32\le2\sigma$ of $\mu_Y(u)$, so by (R3)
\[\P(x\le Q<y)\ge G_Q(u)e^{-u(x+3K)}\frac{K}{80\sigma}\ge G_Q(u)e^{-uy}\frac{K}{80\sigma}\ge G_Q(u)e^{-uy}\,\frac{e(C_2+2C_1)}\sigma .\]
Adding, $\P(P\ge y)\le\P(Q\ge y)+\P(x\le Q<y)=\P(Q\ge x)$. \qed

\section{Remarks}
\textbf{Size of the constant.} The proof gives a very large $C$: one can take $h=5$, $\sigma_0=2000$, $C_1=44$, $C_2=90$, $h_0=7040$, $K=40000$ and $C_0=2K^2$ (then increased by $\frac12$ for the reflected pair), so that $C=4K^2+2=6{,}400{,}000{,}002$. These values were worked out in the AI audit described below, and we rechecked them. In exact or high-precision quantile couplings the construction does far better. For $\mathrm{Bin}(m,\frac12)$ with ratio $\frac23$ and $m$ up to $300$ the distance was $\frac23$ in every case tried. For up to 45 coins with random biases and random weights it was at most $1.00$. For 100 random determinantal processes on at most 8 points with random weights it was at most $1.08$. A targeted search found larger values: two coins with weights $\frac{25}{26},\frac{12}{26}$ and log-odds $-18.8,\,13.8$ give $\frac{37}{26}\approx1.42$, and an example with four coins gives $\frac{10}7\approx1.43$. No growth with the number of coins was seen. We do not know the best constant.

\smallskip\noindent\textbf{On a neighbouring conjecture.} Conjecture 4.5 of the published version of \cite{TT} says that $\lfloor jX/k\rfloor$ is a sum of independent $\{0,\dots,j\}$-valued variables whenever $X$ is PB. This is false for $j/k=3/5$ and $X\sim\mathrm{Bin}(21,\frac12)$, an example found by Liggett \cite{Liggett}. We rechecked it: the generating polynomial has degree 12, with 4 real roots and 4 conjugate pairs, and no grouping of its roots into real factors of degree at most 3 has all coefficients nonnegative.

\smallskip\noindent\textbf{How this was made.} August Norman directed the project, chose to pursue the question, and released this note. Anthropic's Claude (Opus 5.6) proposed the question, found the proof, and wrote the text and the scripts. A separate session of the same model tried to break the proof and found no error. A different AI model, OpenAI's GPT-6.3 Astra, then audited the complete proof at August Norman's request, in the version of commit \texttt{91320b3} of the repository below. It found no error. It also pointed out the discrepancy in Open Problem 4.6 and supplied the explicit constants above, which were added after the audit. The scripts and the Lean files are at \url{https://github.com/purritolover/open-problems}. The scripts are not part of the proof.

\smallskip\noindent\textbf{What is checked in Lean.} Claude also wrote a proof in Lean 4 with Mathlib of the one-variable case: there is one constant $C$ such that for every $a\in[0,1]$ and every PB variable $X$ there are a PB variable $Y$ and a coupling with $|Y-aX|\le C$. It is also stated for variables with real stable generating polynomials, which is Question 3 of \cite{GLP} when $a=2/3$. The Lean proof has no gaps and uses only Lean's three standard axioms. It uses the construction and the overall strategy of this paper, with some shortcuts for one variable. It does not cover Theorem \ref{main} for several variables, the rest of Corollary \ref{cor}, Remark \ref{neces}, the answer to Question 4, or the explicit value of $C$.

\end{document}